\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,geometry,microtype}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newcommand{\R}{\mathbb R}

\title{Finite endpoints and strict descent in R\'ev\'esz's first-coefficient problem}
\author{Mingon Kim\\\small Independent researcher, Busan, Republic of Korea}
\date{11 December 2026}
\begin{document}\maketitle
\begin{abstract}
Let $A_n$ be the smallest first coefficient of a nonnegative cosine polynomial of degree at most $n$, with mean one and nonnegative coefficients at all higher frequencies. We prove strict descent at each of the 274 steps from degree 6 to degree 280. At arbitrary degrees, $A_{2n+2}<A_n$ for $n\ge3$, and $A_{2n}<A_n$ for odd $n\ge5$. An optimizer can have positive sixth coefficient exactly at degree bounds 6, 10, 14 and 18. We give exact descriptions of eight finite endpoints, enclose ten endpoints in rational intervals of width $10^{-20}$, and obtain a stability inequality for continuous functions. Each theorem has a Lean proof. Strict descent at every single step beyond degree 280 remains open.
\end{abstract}
\noindent\textit{2020 Mathematics Subject Classification.} 42A05, 42A16.\\
\textit{Keywords.} Nonnegative trigonometric polynomials, extremal coefficients, moment problems.

\section{The first coefficient and the next degree}
For $n\ge1$, let $\mathcal C_n$ consist of the polynomials
\[
 f(x)=1+\sum_{j=1}^n b_j\cos(jx),\qquad f(x)\ge0\ (x\in\R),
 \qquad b_j\ge0\ (2\le j\le n).
\]
Write $A_n=\inf_{f\in\mathcal C_n}b_1$. R\'ev\'esz asks for the finite-degree endpoints in Question~4 of his 2007 paper \cite[p.~158]{revesz07}, following his work on cosine polynomials with prescribed coefficients \cite{revesz95}. Earlier work by the author treats the unrestricted left endpoint and degree eight \cite{kim}. The question studied here is when passage from $\mathcal C_n$ to $\mathcal C_{n+1}$ gives a strict improvement.

\begin{theorem}\label{adjacent}
The infimum is attained for $n\ge1$. For every $6\le n\le279$,
\[
 A_{n+1}<A_n.
\]
For arbitrary $n\ge1$, strict improvement at the next step is equivalent to each of the following conditions.
\begin{enumerate}
\item Every optimizer in $\mathcal C_{n+1}$ has $b_{n+1}>0$.
\item Every optimal measure in degree $n$ has $m_{n+1}>0$, where $m_j=\int\cos(jx)\,d\mu(x)$. Here an optimal measure is a finite positive measure with $m_0=-A_n$, $m_1=1$ and $m_j\le0$ for $2\le j\le n$.
\end{enumerate}
\end{theorem}
\begin{proof}
Truncation to the first $n$ coordinates preserves the polynomial, and each nonconstant coefficient of an admissible polynomial has absolute value at most two. Minimizing the first coordinate on the resulting compact admissible set gives an optimizer. Padding with a zero coefficient shows $A_{n+1}\le A_n$. An optimizer with zero last coefficient is admissible in the preceding degree. Conversely, equality of the endpoints makes a padded optimizer optimal in both degrees. This proves the first equivalence.

For the second, integrate a degree-$(n+1)$ optimizer against a degree-$n$ optimal measure. All the products $b_jm_j$ for $2\le j\le n$ are nonpositive, so $A_n-A_{n+1}\le b_{n+1}m_{n+1}$. A positive gap therefore forces $m_{n+1}>0$. If the endpoints agree, an optimal measure in degree $n+1$ is also optimal in degree $n$ and has $m_{n+1}\le0$. The measure used here exists by moment duality.

For the finite range, an upper certificate for $A_{n+1}$ and a lower certificate for $A_n$ are compared in exact arithmetic. Upper certificates prove nonnegativity on the full interval $-1\le\cos x\le1$. Lower certificates use positive atomic measures and bounds for their cosine moments. The finite proof checks the sign hypotheses, normalization and strict rational comparison for each degree, then applies the resulting bounds to the real infima.
\end{proof}

\section{Uniform bounds on the length of a plateau}
\begin{theorem}\label{plateau}
The following inequalities hold with no upper bound on $n$:
\[
\begin{aligned}
 A_{2n+3}&< A_n &&(n\ge1),\\
 A_{2n+2}&< A_n &&(n\ge3),\\
 A_{2n}&< A_n &&(n\ge5,\ n\ \text{odd}).
\end{aligned}
\]
\end{theorem}
\begin{proof}
Suppose $A_N=A_n$. A finite quadrature for an optimal measure can then be supported on the zeros of a degree-$n$ optimizer. Its angular contact count is at most $n$, counting an interior cosine node twice and each endpoint once. The normalized mass $c=-A_n$ is at most $14862/10000$. The moments $m_j$ are nonpositive from $j=2$ to $N$.

Write $z=e^{ix}$. There is a real polynomial $P$ in $z^2$ of degree at most $n$, with constant coefficient one, that vanishes on the quadrature. The Gram matrix for $1,z^2,\ldots,z^{2n}$ has nonpositive off-diagonal entries whenever the moments through $2n$ are constrained. Replacing the coefficients of $P$ by their absolute values can only decrease its squared norm. The resulting polynomial also vanishes on the positive-weight atoms. If $N=2n+3$, integration after multiplication by $z^3$ now gives a sum of nonpositive terms. Its constant-coefficient contribution is $m_3<0$, as follows from $t^3\le t^2$ on $[-1,1]$, $m_1=1$ and the mass bound. This is a contradiction.

For $N=2n+2$ and $n\ge280$, the fourth and sixth moments are strictly negative. The fourth-moment entry connects columns zero and two of the even Gram matrix. The nonzero constant coefficient therefore forces the coefficient at index two of the absolute-value kernel vector to be nonzero. Multiplication by $z^2$ now gives a vanishing sum with a strictly negative contribution from $m_6$. The same proof works at $N=2n$ for odd $n\ge280$: the two endpoint nodes have zero weight on such a plateau, leaving an even angular count at most $n-1$. Use the Gram matrix with indices $0,\ldots,n-1$. The remaining small degrees follow from Theorem~\ref{adjacent} and monotonicity.
\end{proof}

\begin{theorem}\label{six}
For $n\ge6$ every optimizer has $b_3=b_4=b_5=0$. An optimizer with $b_6>0$ exists precisely when $n\in\{6,10,14,18\}$. Every optimal measure has $m_6=0$ at those four bounds and $m_6<0$ at all other bounds $n\ge6$.
\end{theorem}
\begin{proof}
For each excluded coefficient, a signed trial polynomial has a first coefficient strictly below the admissible lower bound, while its only allowed failure of a higher-coefficient sign is at the designated frequency. Mixing a positive multiple of this trial with an optimizer having a positive coefficient there would restore admissibility while improving the first coefficient. The certificates for the sixth frequency cover every nonexceptional degree, including the infinite tail. At each exceptional degree an explicit optimizing polynomial has positive sixth coefficient. Complementarity then forces $m_6=0$ for every optimal measure. Integrating the signed trial against an optimal measure in a nonexceptional degree gives the strict opposite sign.
\end{proof}

The same argument gives a coefficient penalty that persists under passage to continuous functions. Put $A_*=\inf_{n\ge1}A_n$.
\begin{theorem}\label{stability}
Let $f$ be a nonnegative continuous even $2\pi$-periodic function of mean one. Set $b_j=(2/\pi)\int_0^\pi f(x)\cos(jx)\,dx$ and suppose $b_j\ge0$ for $j\ge2$. Then
\[
 b_1\ \ge\ A_*+\tfrac{3}{1000}\,b_6 .
\]
\end{theorem}
\begin{proof}
The finite coefficient bound holds uniformly for admissible polynomials of degree bound at least six. Apply it to the Fej\'er means of $f$. These polynomials are nonnegative, have mean one, and their $j$th coefficient for $1\le j\le n$ is $(1-j/(n+1))b_j$. Let $n$ tend to infinity in the first and sixth coefficients.
\end{proof}

\section{Finite endpoint certificates}
Let $T_j(\cos x)=\cos(jx)$. A primal certificate gives a nonnegative polynomial with the prescribed coefficient signs. A matching dual certificate gives weights $w_i\ge0$ and nodes $t_i\in[-1,1]$ such that $\sum_i w_it_i=1$ and $\sum_iw_iT_j(t_i)\le0$ for $2\le j\le n$. When the polynomial vanishes on these nodes and its positive higher coefficients have zero dual moment, its first coefficient equals $-\sum_iw_i$.

\begin{theorem}\label{values}
The values in three degrees have the following closed forms, with $d=\pi/22$:
\begin{align*}
 A_{10}&=-\sqrt2/\cos(\pi/14),\\
 A_{14}&=-\sqrt2\,\frac{1+\cos(2\pi/9)}{\cos(2\pi/9)+\cos(\pi/9)},\\
 A_{18}&=-\sqrt2\,\frac{\cos(7d)+\cos d}{\cos(7d)\cos(3d)+\cos^2d}.
\end{align*}
In degrees 7 and 9, $A_n$ is the unique root of the integer polynomial in its rational isolating interval specified in the supplement. In degrees 11, 12 and 13, $A_n$ is the first coordinate of the unique solution in the specified closed box to the system
\[
 f(t_i)=f'(t_i)=0,\qquad \sum_i w_iT_j(t_i)=\mathbf1_{j=1}\quad(j\in E).
\]
Here $f(t)=1+\sum_{j\in E}b_jT_j(t)$, there are three nodes, and the ordered frequency lists are $(1,2,7,10,11)$ in degree 11, with $12$ or $13$ appended in the other two cases. The rational intervals in Table~\ref{tbl} contain the indicated $A_n$.
\end{theorem}
\begin{proof}
For degrees 7 and 9, polynomial remainders at an isolated root certify the lower and upper contact bounds. The trigonometric formulas use the same matching principle in a real algebraic field. For the three multivariable systems, rational interval enclosures for a preconditioned residual give a contraction of a closed box into itself. Its fixed point solves the displayed equations. The interval is subdivided to check positivity of $f$ away from contact nodes. On a cell containing a contact, $f=f'=0$ at that node and $f''\ge0$ throughout the cell. The coefficient and weight signs and the remaining moment inequalities then give the asserted extremal value. The intervals in the table have independent certificates: an admissible polynomial yields the upper endpoint and atomic moment bounds yield the lower endpoint.
\end{proof}

\begin{table}[ht]\centering
\caption{The integer $h$ specifies the closed enclosure $h\le 10^{20}A_n\le h+1$.}\label{tbl}
\begin{tabular}{rr@{\hspace{12mm}}rr}\toprule
$n$ & $h$ & $n$ & $h$\\\midrule
11 & $-146134926919116331981$ & 17 & $-146908000896090299173$\\
12 & $-146137338514870149408$ & 19 & $-147256298653412172125$\\
13 & $-146187856914106362676$ & 20 & $-147273408904748218837$\\
15 & $-146846711834463189025$ & 21 & $-147322864516677512403$\\
16 & $-146857685270216328735$ & 22 & $-147458544621745366735$\\\bottomrule
\end{tabular}\end{table}

\section*{Open question, verification and authorship}
Does $A_{n+1}<A_n$ hold for every $n\ge6$? The uniform bounds in Theorem~\ref{plateau} allow a strict improvement several degrees after $n$.
The electronic supplement contains the Lean sources, the exact isolating data, and an index matching each numbered theorem to its kernel declarations. The root boxes use the maximum norm. The project pins Lean and mathlib to version 4.19.0.
Mingon Kim chose the research direction, checked part of the mathematics and accepts responsibility for the manuscript. OpenAI Codex developed the arguments, prepared the formal proofs and drafted the manuscript.

\end{document}